\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{setspace}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathcal H}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\mathcal D'}
\newcommand{\dd}{\,d}
\newcommand{\jj}{\mathrm{j}}
\begin{document}
\title{Phase retrieval for stationary Schr\"odinger evolutions}
\author{Ben Pineau}
\address{Courant Institute School of Mathematics, Computing, and Data Science, New York University, New York, NY 10012}
\email{brp305@nyu.edu}
\author{Jo\~ao P. G. Ramos}
\address{Instituto de Matem\'atica Pura e Aplicada (IMPA), Estrada Dona Castorina 110, 22460-320, Rio de Janeiro, Brazil}
\email{joao.ramos@impa.br}
\author{Mitchell A. Taylor}
\address{Mathematical Institute, University of Oxford, Andrew Wiles Building, Radcliffe Observatory Quarter, Woodstock Road, Oxford OX2 6GG, United Kingdom}
\email{mitchell.taylor@maths.ox.ac.uk}
\begin{abstract}
The modulus of a one-dimensional stationary Schr\"odinger evolution can determine its phase up to one constant. For semibounded Hamiltonians in Masuda's class, an open interval of observations suffices for solutions continuous into $H^1$ on that interval. For real Faddeev-class potentials, all spacetime observations suffice for arbitrary square-integrable initial data. For a smooth compactly supported potential, arbitrary square-integrable data can be recovered from observations confined to one free exterior half-line. The last proof uses the current to recover a bilinear Wronskian and filters its total temporal energy to obtain analytic spatial profiles.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
If one knows how the density of a wave moves, what remains unknown about its phase? At a single time, multiplying the wave by a spatially varying unimodular function leaves the density unchanged. In one dimension, watching the density evolve determines the spatial derivative of the current. Integrating from a spatial end can then determine the current itself. Wherever a regular wave does not vanish, these two quantities determine the spatial derivative of its phase. The question is whether they determine \emph{one global phase}, even for square-integrable waves or when only one side of the potential is visible.

We consider the stationary equation $if_t+f_{xx}=Vf$ on the line. For a self-adjoint realization $H$ of $-\partial_x^2+V$, write $u(t)=e^{-itH}u_0$ and $v(t)=e^{-itH}v_0$ when the data are given at time zero. Let $\T=\{z\in\C:|z|=1\}$.

\begin{theorem}[Masuda class]\label{thm:A}
Let $V\in L^\infty_{\rm loc}(\R;\R)$. Assume $-\partial_x^2+V$ on $C_c^\infty(\R)$ is essentially self-adjoint and its closure is bounded from below. Let $u,v\in C(\R;L^2(\R))$ solve $if_t+f_{xx}=Vf$ in distributions. Suppose that on a nonempty open interval $I\subset\R$, $u,v\in C(I;H^1(\R))$ and $|u|=|v|$ almost everywhere on $I\times\R$. Then $v(t)=\zeta u(t)$ in $L^2(\R)$ for every $t\in\R$ and some $\zeta\in\T$.
\end{theorem}

For arbitrary square-integrable data, the next result replaces the $H^1$ regularity assumption by a decay assumption on the potential and uses all times. The Faddeev class is
\[
 L^1_1(\R)=\left\{V:\R\to\C\ \text{measurable}:\int_{\R}(1+|x|)|V(x)|\dd x<\infty\right\}.
\]
\begin{theorem}[Stationary potentials in the Faddeev class]\label{thm:B}
Let $V\in L^1_1(\R)$ be real and let $H=-\partial_x^2+V$ be its self-adjoint quadratic-form realization. Let $u_0,v_0\in L^2(\R)$. If $|e^{-itH}u_0(x)|=|e^{-itH}v_0(x)|$ almost everywhere on $\R^2$, then $v_0=\zeta u_0$ for some $\zeta\in\T$.
\end{theorem}

\begin{theorem}[Observation on one exterior half-line]\label{thm:C}
Let $V\in C_c^\infty(\R;\R)$, let $H=-\partial_x^2+V$, and choose $R\in\R$ with $\supp V\subset(-\infty,R]$. Let $u_0,v_0\in L^2(\R)$. If $|e^{-itH}u_0(x)|=|e^{-itH}v_0(x)|$ almost everywhere on $\R\times(R,\infty)$, then $v_0=\zeta u_0$ for some $\zeta\in\T$.
\end{theorem}

Theorems~\ref{thm:A} and \ref{thm:B} exchange different assumptions: the first permits potentials that grow at infinity and needs observations only on a time interval; the second includes negative eigenvalues and a zero-energy resonance in the short-range case. Theorem~\ref{thm:C} trades a free exterior for a smaller observation region. Its measurements include all times but need not see the support of the potential at all.

When the solutions lie in $H^1$, equality of the currents fixes the relative phase on any rectangle where the wave is nonzero; Masuda's theorem then extends the relation globally. For general Faddeev potentials we take the Fourier transform of the density in time. It isolates the \emph{difference} of two spectral energies. Once that difference is fixed, it suffices to separate the remaining energy \emph{sum}. An integral of the product equations against $(s-\lambda)^{-1}$ replaces the variable sum $s$ by a negative parameter $\lambda$; the auxiliary equation cannot support a product decaying at both infinities below the spectrum. On the free half-line, the current is still available in a weak sense. It forces the Wronskian of the two waves to vanish. Unlike the density, that Wronskian uses two forward waves, so its temporal frequencies are energy \emph{sums}. One time filter therefore applies Gaussian damping to both continuum profiles at once. The Wronskian of the resulting entire spatial functions determines a single constant of proportionality.

The free evolution gives a useful comparison. Jaming's fractional Fourier transform formulation yields full-line recovery from all times \cite[Theorem 5.1(1)]{jaming14}. The number of times is a separate issue: three quadratures need not determine a pure state \cite{carmeli}, and Fang and Hou give indistinguishable free data for any prescribed finite set of times \cite[Theorem 1.1 and Section 1.2]{fanghou}. Here the time interval or the full time axis is part of the hypothesis.

What changes when there is a potential, as in Jaming's Question I.2 \cite{jaming25}? The companion article \cite[Theorem A]{companion} proves full-line recovery on an open time interval for mild solutions when the potential lies locally in $L_t^1L_x^\infty+L_{t,x}^2$. It already covers the overlap of that class with the potentials of Theorem~\ref{thm:B}, and covers the potentials of Theorem~\ref{thm:C} \emph{with full-line measurements}. It does not turn exterior observations into full-line observations. The weak-current calculation below uses the companion article's Wronskian reduction, but Gaussian damping on the free side takes the place of its higher-dimensional continuation theorem.

Section~\ref{sec:background} gives the common conventions and the standard continuation and scattering inputs. Sections~\ref{sec:A}--\ref{sec:C} prove the three theorems in order.

\subsection{Statement on LLM usage}
This is a companion to \cite{companion}. The original version's disclosure describes its main ideas and proofs as human-devised and guided, and its text as entirely machine-written. In this revision a language model audited the arguments, identified the failure in the original proof of Theorem~\ref{thm:C}, and developed and wrote the replacement proof using the Wronskian reduction of \cite{companion} and a total-energy time filter. The model also assisted with literature searches, exposition, source preparation, and internal checks. The revision does not report an independent mathematical review of the replacement proof.
\section{Background and conventions}\label{sec:background}
Use $\widehat f(\xi)=(2\pi)^{-1/2}\int e^{-ix\xi}f(x)\dd x$ and inner products linear in the first variable. We use the complex-bilinear pairing for distributions. To test a temporal frequency $\omega$ in $e^{-it\omega}$ against $\chi\in C_c^\infty(\R)$, integrate in time against $(2\pi)^{-1}\int e^{it\omega}\chi(\omega)\dd\omega$. Values of spectral representatives on null sets are immaterial. For $a,b\in L^2$ on the same observation set,
\begin{equation}\label{eq:density-cont}
 \big\||a|^2-|b|^2\big\|_1\le (\|a\|_2+\|b\|_2)\|a-b\|_2.
\end{equation}
In particular, equality almost everywhere in spacetime for $L^2$-continuous evolutions gives equality of densities in $L^1$ at every observed time.

\begin{proposition}[Masuda, one-dimensional nonmagnetic case]\label{prop:masuda}
Let $H$ satisfy the assumptions of Theorem~\ref{thm:A}. A distributional solution $f\in C(\R;L^2(\R))$ that vanishes on a nonempty open subset of spacetime vanishes identically. Such a weak solution is the unitary orbit of any of its time slices.
\end{proposition}
\par Masuda's theorem and the preliminary lemma give these two conclusions \cite[pp.~361--363]{masuda}. The exceptional set allowed there has connected open complement of full measure, which in one dimension must be the whole line. The locally bounded potential here is also locally square-integrable. In the weak formulation the equation reads $\iint f(-i\phi_t+\phi_{xx}-V\phi)=0$ for $\phi\in C_c^\infty(\R^2)$. For a weak solution on just an open time interval, the time mollification in the preliminary lemma also gives uniqueness there: between any two interior times use a compact subinterval in which to mollify, and the smoothed equation gives the unitary evolution between those times. Passing to the limit uses strong $L^2$ continuity. Thus the restriction extends uniquely by the group.

\begin{proposition}[One-dimensional scattering representation]\label{prop:scat}
Let $V\in L^1_1(\R)$ be real and let $H$ be the self-adjoint form realization. There is no singular continuous spectrum, the absolutely continuous spectrum is $[0,\infty)$ of multiplicity two, and the negative spectrum is a finite set of simple eigenvalues $E_j=-\kappa_j^2$, $0<\kappa_1<\cdots<\kappa_N$. There are no nonnegative eigenvalues. There is a unitary spectral transform $\mathcal F:L^2(\R)\to\C^N\oplus L^2(\R_+;\C^2)$, with real normalized bound eigenfunctions $\varphi_j$ and physical incidence eigenfunctions $e_\alpha(x,k)$, $k>0$, $\alpha=1,2$. For $\mathcal Ff=(c_j;g_1,g_2)$,
\begin{equation}\label{eq:scat}
 e^{-itH}f=\sum_j c_j e^{-itE_j}\varphi_j+\sum_{\alpha=1}^2\int_0^\infty e^{-itk^2}g_\alpha(k)e_\alpha(\cdot,k)\dd k
\end{equation}
in $L^2_x$. At each $k>0$ the two $e_\alpha(\cdot,k)$ form a basis of solutions at energy $k^2$. Uniformly over $k>0$ and $x$ in a compact set $K$,
\begin{equation}\label{eq:local-scat}
 |e_\alpha(x,k)|\le C_K,\qquad |\partial_xe_\alpha(x,k)|\le C_K(1+k).
\end{equation}
At either end $x\to\sigma\infty$, $\sigma\in\{+,-\}$, there are bounded coefficients $c^\sigma_{\alpha,\varepsilon}(k)$ and remainders with $\lim_{x\to\sigma\infty}\sup_{k>0}|r^\sigma_\alpha(x,k)|=0$ such that
\begin{equation}\label{eq:scat-tail}
 e_\alpha(x,k)=\sum_{\varepsilon=\pm1}c^\sigma_{\alpha,\varepsilon}(k)e^{i\varepsilon kx}+r^\sigma_\alpha(x,k).
\end{equation}
At the two ends, $\varphi_j(x)=a_j^\pm e^{-\kappa_j|x|}(1+o(1))$ with $a_j^\pm\ne0$. No nonresonance assumption at zero is needed.
\end{proposition}
\par We use the standard spectral resolution on the line \cite{deift,egorova,teschl}. To specify the normalization and uniformity, take the Jost solutions $f_\pm(x,k)\sim e^{\pm ikx}$ at their respective ends and use $e_1=(2\pi)^{-1/2}Tf_+$ and $e_2=(2\pi)^{-1/2}Tf_-$. The Wronskian formula $T(k)=2ik/W(f_-,f_+)$ gives $T(k)\ne0$ for $k>0$, and the scattering relations give $|T|,|R_\pm|\le1$. In particular the physical channels form a basis. The transformation-operator bound at the natural end of each Jost solution gives uniform convergence of $f_\pm e^{\mp ikx}$ to 1. For instance the bound for its error at the right is $e^{\gamma_+(x)}\int_x^\infty (y-x)|V(y)|\dd y$, where $\gamma_+(x)$ is that same tail integral. It tends to zero. The scattering identity $Tf_+(x,k)=f_-(x,-k)+R_-(k)f_-(x,k)$ transfers the expansion to the other end; the second channel follows in the same way, using $f_\pm(x,-k)=\overline{f_\pm(x,k)}$. The local bound and its derivative version follow from the transformation-operator bounds for $f_\pm e^{\mp ikx}$ and its derivative; differentiating the plane-wave factor costs $k$. The uniform estimates are for physical channels and do not divide by the zero-energy transmission coefficient. The bound-state tails follow also from the decaying/growing bases proved below in Lemma~\ref{lem:dichotomy}.
\section{Proof of Theorem \ref{thm:A}}\label{sec:A}
The current determines the spatial derivative of the relative phase wherever the waves are nonzero. With $H^1$ regularity this leaves two questions: can the phase still vary in time, and what happens across zeros? We only need constancy on one nonzero rectangle. Masuda's theorem then gives the same phase everywhere.

For $f\in H^1(\R)$ set $\rho_f=|f|^2$ and $\jj_f=\operatorname{Im}(\overline f f_x)$. Cauchy--Schwarz gives $\|\jj_f\|_1\le\|f\|_2\|f_x\|_2$.
\begin{lemma}[Recovery of the current]\label{lem:current}
Under the hypotheses of Theorem~\ref{thm:A}, $\jj_u=\jj_v$ and $\overline u u_x=\overline v v_x$ almost everywhere on $I\times\R$.
\end{lemma}
\begin{proof}
\par The spatial derivative of the current is read from the continuity equation. In the smooth calculation $f_t=if_{xx}-iVf$, and the real potential makes no contribution to $2\operatorname{Re}(\overline f f_t)$. This yields
\begin{equation}\label{eq:continuity}
 \partial_t |f|^2+2\partial_x\operatorname{Im}(\overline f f_x)=0.
\end{equation}
\par For the stated regularity, locally mollify the equation in space and time with $Vf$ as its source. On compact rectangles $(Vf)_\epsilon\to Vf$ in $L^2$ by local boundedness of $V$ and strong continuity into $H^1$. Products of the mollified wave with this source or with its mollified spatial derivative converge in $L^1$ by Cauchy--Schwarz. The limiting potential term is purely imaginary, so \eqref{eq:continuity} holds in distributions. Subtract the two equations: equality of densities leaves $\partial_x(\jj_u-\jj_v)=0$.
\par To determine the spatial constant, average $\jj_u-\jj_v$ against any smooth compactly supported time function. The result is in $L^1(\R_x)$ and has distributional derivative zero. It is a constant because it annihilates all tests of integral zero, which are derivatives of compactly supported tests. The only integrable constant on the line is zero. Since this holds for every time test and products of spatial and temporal tests determine the distribution, the currents agree. The real part of $\overline f f_x$ is $\frac12\partial_x |f|^2$, so both parts agree.
\qedhere
\end{proof}

An $H^1(\R)$ function has a continuous representative with $|f(x)-f(y)|\le |x-y|^{1/2}\|f_x\|_2$ and tends to zero at both infinities by this bound and square integrability. The continuous embedding in $C_0(\R)$ gives jointly continuous $u,v$ on $I\times\R$. They have equal modulus everywhere there. Set $\Omega=\{(t,x)\in I\times\R:u(t,x)\ne0\}$.
\begin{lemma}[Local relative phase]\label{lem:relative}
On each connected component of $\Omega$ there is a constant $\zeta\in\T$ with $v=\zeta u$.
\end{lemma}
\begin{proof}
\par In a rectangle $J\times O$ compactly contained in $\Omega$, the quotient $q=v/u$ belongs to $C(J;H^1(O))$ by the Sobolev chain and product rules and the lower bound on $|u|$. It has modulus one. The equality of complex currents gives $0=\overline v v_x-\overline u u_x=|u|^2\overline q q_x$, so $q$ is spatially constant for almost every time. Continuity extends this to every time: $v=c(t)u$ on the rectangle.
\par To show this scalar does not vary in time, test the two equations together. For a nonzero, nonnegative $\chi\in C_c^\infty(O)$ put $A(t)=\int\chi\,\overline u v\dd x$ and $B(t)=\int\chi|u|^2\dd x$. Thus $A=cB$ and $B>0$. The two potential contributions cancel, and integrating once in space gives
\begin{equation}\label{eq:relative-flux}
 A'=i\int\chi'(\overline{u_x}v-\overline u v_x)\dd x,
 \qquad B'=i\int\chi'(\overline{u_x}u-\overline u u_x)\dd x.
\end{equation}
\par The same local mollification as for the continuity equation proves these identities distributionally with $L^1_{\rm loc}(J)$ right sides. Hence $A,B$, and $c=A/B$ are locally absolutely continuous. Since $v=c(t)u$ and $v_x=c(t)u_x$ on the support of the integrals, $A'=cB'$. The quotient rule gives $c'B=0$, so $c$ is constant. The quotient is now locally constant on $\Omega$, hence constant on each component, since the preimage of any of its values is both open and closed there.
\qedhere
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:A}]
\par If $\Omega$ is empty, both solutions vanish on $I\times\R$ and hence identically by Masuda. Otherwise take the constant $\zeta$ from one component. The distributional solution $v-\zeta u\in C(\R;L^2)$ vanishes on that nonempty open set, so Masuda again gives global vanishing.
\qedhere
\end{proof}
\section{Proof of Theorem \ref{thm:B}}\label{sec:B}
At a fixed temporal frequency, the density combines products of modes whose energies differ by that frequency. To recover the initial state it suffices to separate those products: almost every nonzero gap for the continuum and mixed terms, and each of the finitely many bound-state gaps. We first show that the continuum weights really are integrable along almost every gap. We then separate the energy sums at one such gap before applying the result to the density.

\subsection{Why the fixed-gap weights are integrable}\label{subsec:shell}
For $k,\ell>0$, use the coordinates
\begin{equation}\label{eq:jac}
 \begin{gathered}
 \delta=k^2-\ell^2,\qquad s=k^2+\ell^2,\qquad s>|\delta|,\\
 k=\sqrt{(s+\delta)/2},\qquad\ell=\sqrt{(s-\delta)/2},\qquad
 dk\,d\ell=\frac{d\delta\,ds}{4\sqrt{s^2-\delta^2}}.
 \end{gathered}
\end{equation}
The product of two $L^2$ spectral coefficients is a rank-one kernel. Its structure, rather than a general $L^2$ bound in two variables, is what makes the density restriction at a fixed gap usable.
\begin{lemma}[Rank-one integral over a gap strip]\label{lem:shell}
Let $f,g\in L^2(\R_+)$ and let $I\subset[-M,M]$ be a bounded interval, $M>0$. Then
\begin{equation}\label{eq:shell}
 \iint_{k,\ell>0\, :\, k^2-\ell^2\in I}|f(k)g(\ell)|\dd k\dd\ell
 \le \sqrt{2M}\|f\|_2\|g\|_2 .
\end{equation}
In the coordinates \eqref{eq:jac}, $f(k)g(\ell)/(4\sqrt{s^2-\delta^2})$ belongs to $L^1(ds)$ for almost every $\delta$, with the $L^1(ds)$ norm locally integrable in $\delta$.
\end{lemma}
\begin{proof}
\par At fixed $k$, the strip allows $\ell^2$ between $\max(0,k^2-M)$ and $k^2+M$. The length in $\ell$ is at most $\sqrt{2M}$: for $k^2\le M$ this follows from the upper endpoint; for $k^2>M$ subtract the two square roots to get $2M/(\sqrt{k^2+M}+\sqrt{k^2-M})$. The same bound holds with $k$ and $\ell$ interchanged. Schur's test gives operator norm $\le\sqrt{2M}$ for the positive strip kernel, proving \eqref{eq:shell}. The map \eqref{eq:jac} is a diffeomorphism onto $s>|\delta|$ (the determinant is $8k\ell$ in absolute value). Tonelli and a countable exhaustion by bounded gap intervals give the slice assertion.
\qedhere
\end{proof}
The restriction to rank-one kernels matters here. The weight in \eqref{eq:jac} is comparable to $1/s$ at large $s$ on $1<\delta<2$. A general kernel equal to $(\log s)^{-3/4}$ there for $s>3$, and zero elsewhere, is in $L^2(dk\,d\ell)$ but fails the claimed $L^1$ property for every $1<\delta<2$. A mixed kernel needs only the change $|\delta|=k^2+\kappa_j^2$: its $L^1$ norm on a bounded gap interval is bounded by a constant times the integral of its continuum coefficient over a bounded $k$ interval. Two bound modes instead give a temporal point mass.

\subsection{How a product remembers its two energies}\label{subsec:product}
A product satisfies an equation in which the energy sum appears linearly. The Wronskian of the two factors supplies a fourth coordinate and avoids differentiating the potential.
\begin{lemma}[Product system]\label{lem:product}
Let $V\in L^1_{\rm loc}(\R)$, $E,F\in\C$, and let $y,z\in W^{2,1}_{\rm loc}(\R)$ solve $-y''+Vy=Ey$, $-z''+Vz=Fz$. Set $\delta=E-F$, $s=E+F$, and $(A,B,C,D)=(yz,y'z+yz',y'z-yz',y'z')$. These four functions are locally absolutely continuous and satisfy
\begin{equation}\label{eq:product}
 A'=B,\qquad B'=(2V-s)A+2D,\qquad C'=-\delta A,
 \qquad D'=(V-s/2)B+(\delta/2)C.
\end{equation}
Writing $S_E,S_F$ for the two solution spaces, the map $S_E\otimes S_F$ to the solution space of \eqref{eq:product} induced by these coordinates is an isomorphism.
\end{lemma}
\begin{proof}
\par The product rules are valid almost everywhere because $y,z,y',z'$ are locally absolutely continuous. The first three equations follow by substituting $y''=(V-E)y$, $z''=(V-F)z$. For the last one substitute $y'z=(B+C)/2$, $yz'=(B-C)/2$ into $(V-E)yz'+(V-F)y'z$. To see that the coordinates lose no tensor information, evaluate each factor and its derivative at a common point $x_0$. Ordinary differential equation uniqueness and existence with locally integrable coefficients identify each solution space with $\C^2$, and its tensor product with the four coordinates $yz,y'z,yz',y'z'$. The change to $(A,B,C,D)$ is invertible there. The four-dimensional integral system has the same uniqueness and existence, giving the isomorphism.
\qedhere
\end{proof}

\begin{lemma}[Independence at unequal energies]\label{lem:independence}
If $E\ne F$ and $(y_1,y_2)$, $(z_1,z_2)$ are bases of $S_E,S_F$, then the four functions $y_i z_j$ are linearly independent.
\end{lemma}
\begin{proof}
\par A relation among the products gives a tensor whose scalar coordinate $A$ is identically zero. In \eqref{eq:product}, the first equation gives $B=0$, the second gives $D=0$, and the fourth gives $(\delta/2)C=0$. Because the gap is nonzero, the state and the original tensor are zero. Its four basis coefficients thus vanish.
\qedhere
\end{proof}

We will replace the energy sum by a sufficiently negative auxiliary sum. The following tail behavior is what makes that replacement useful. It is enough on the main route to retain the two exponential rates at each end and the fact that a solution decaying at both ends is an eigenfunction; the fixed-gap argument continues in Section~\ref{subsec:fixed}.
\begin{lemma}[Negative-energy dichotomy]\label{lem:dichotomy}
For real $V\in L^1(\R)$ and $G=-\kappa^2<0$, at either end $x\to\sigma\infty$ ($\sigma=\pm1$), there is a basis $y^d_{G,\sigma},y^g_{G,\sigma}$ of $S_G$ with
\[
 \begin{aligned}
 y^d_{G,\sigma}&=e^{-\sigma\kappa x}(1+o(1)), & (y^d_{G,\sigma})'&=-\sigma\kappa e^{-\sigma\kappa x}(1+o(1)),\\
 y^g_{G,\sigma}&=e^{\sigma\kappa x}(1+o(1)), & (y^g_{G,\sigma})'&=\sigma\kappa e^{\sigma\kappa x}(1+o(1)).
 \end{aligned}
\]
If the two lines $L^d_{G,\sigma}=\operatorname{span}y^d_{G,\sigma}$ coincide, $G$ is an eigenvalue of the quadratic-form realization.
\end{lemma}
\begin{proof}
\par On a right-hand tail a solution decaying like $e^{-\kappa x}$ is obtained by solving the Volterra equation
\begin{equation}\label{eq:volterra}
 y(x)=e^{-\kappa x}+\frac1\kappa\int_x^\infty\sinh(\kappa(t-x))V(t)y(t)\dd t.
\end{equation}
\par For $m=e^{\kappa x}y$, the integral operator has kernel $[1-e^{-2\kappa(t-x)}]V(t)/(2\kappa)$. Its $L^\infty$ norm on a sufficiently far tail is less than 1. The fixed point therefore satisfies $m\to1$ by the vanishing $L^1$ tail of $V$, and differentiation gives $m'(x)=-\int_x^\infty e^{-2\kappa(t-x)}V(t)m(t)\dd t\to0$. The equation gives the required decaying solution, extended by the initial-value problem. On a tail where it is nonzero, reduction of order gives the growing solution
\begin{equation}\label{eq:reduction-order}
 y^g_{G,+}(x)=2\kappa y^d_{G,+}(x)\int_{x_0}^x (y^d_{G,+}(t))^{-2}\dd t.
\end{equation}
\par The integral has asymptotic $e^{2\kappa x}(1+o(1))/(2\kappa)$, obtained by comparing the integrand to $e^{2\kappa t}$ on a sufficiently far tail. Differentiating \eqref{eq:reduction-order} gives the derivative asymptotic and the nonzero Wronskian $2\kappa$. Reflect $x$ to get the left-hand basis.
\par A nonzero solution in both decaying lines belongs to $H^1$, by the tails of it and its derivative. The form domain is $H^1$ (use $\int |V||h|^2\le \|V\|_1\|h\|_\infty^2\le 2\|V\|_1\|h\|_2\|h'\|_2$ and the resulting infinitesimal form bound). Its distributional equation gives $\int y'\overline{h'}+Vy\overline h=G\int y\overline h$ first for smooth compact tests and then for the whole form domain by continuity. Thus $y\in D(H)$ and $Hy=Gy$.
\qedhere
\end{proof}

\subsection{A fixed gap: separating the remaining energy sum}\label{subsec:fixed}
Fix $\delta\ne0$. For $s>|\delta|$ use $(E,F)=((s+\delta)/2,(s-\delta)/2)$ and let $X_{\alpha\beta}(x,s)$ denote the product state of $e_\alpha(x,\sqrt E)$ and $\overline{e_\beta(x,\sqrt F)}$; write $A_{\alpha\beta}$ for its scalar coordinate. Include the following finite family of mixed states $X_\rho$, with coordinates $A_\rho$ and sums $s_\rho$. For $\delta>\kappa_j^2$, the two products are $e_\alpha(x,\sqrt{\delta-\kappa_j^2})\varphi_j(x)$; for $\delta<-\kappa_j^2$ they are $\varphi_j(x)\overline{e_\alpha(x,\sqrt{-\delta-\kappa_j^2})}$. In either case the sum is $s_\rho=|\delta|-2\kappa_j^2\in(-|\delta|,|\delta|)$ and the gap is $\delta$. Index the states by $j$ and channel, combining any repeated occurrence of the same state.

\begin{proposition}[Fixed-gap injectivity]\label{prop:fixed}
At any such nonzero gap, suppose $q_{\alpha\beta}\in L^1((|\delta|,\infty))$ and the complex numbers $a_\rho$ satisfy
\begin{equation}\label{eq:fixed-relation}
 W(x):=\sum_{\alpha,\beta}\int_{|\delta|}^\infty q_{\alpha\beta}(s)A_{\alpha\beta}(x,s)\dd s
       +\sum_\rho a_\rho A_\rho(x)=0\qquad (x\in\R).
\end{equation}
Then each $q_{\alpha\beta}$ is zero almost everywhere and each $a_\rho$ is zero.
\end{proposition}
\begin{proof}
\par The obstacle is that the products in the relation solve different equations: their gap is the same but their sums vary. The dependence on the sum in \eqref{eq:product} is linear, so we can replace $s$ by a fixed $\lambda$ using $s/(s-\lambda)=1+\lambda/(s-\lambda)$. The term from 1 gives the unweighted relation $W=0$ (or its derivative), leaving the equation at $\lambda$. Choose $\lambda$ below all the sums and set
\begin{equation}\label{eq:integrated-state}
 Z_\lambda(x)=\sum_{\alpha,\beta}\int_{|\delta|}^\infty\frac{q_{\alpha\beta}(s)X_{\alpha\beta}(x,s)}{s-\lambda}\dd s
           +\sum_\rho\frac{a_\rho X_\rho(x)}{s_\rho-\lambda}.
\end{equation}
\par To justify this substitution, first cut off the large $s$ values before differentiating. The four component bounds on compact $x$ sets are $O(1)$, $O(\sqrt{1+s})$, $O(\sqrt{1+s})$, $O(1+s)$ by \eqref{eq:local-scat}. Thus $Z_\lambda$ is locally a uniform limit of truncated integrals. In detail, use smooth compactly supported cutoffs in $s>|\delta|$ between zero and one, tending to one pointwise, leaving the mixed terms unchanged. Use the same cutoff in $W$ to form $W_n$. Apply \eqref{eq:product} inside each truncated integral. Besides the terms of \eqref{eq:product} with sum $\lambda$, the equations for the second and fourth components gain, respectively, $-W_n$ and $-W_n'/2$. The latter comes from $B=A'$. The bounds give $W_n\to0$ locally uniformly, hence $W_n'\to0$ distributionally. Since $V$ is locally integrable, multiplication by $V$ also passes to the limit when the components converge locally uniformly. The limiting equations have locally integrable right sides, so the components are locally absolutely continuous. In particular $Z_\lambda$ is a product-system state at auxiliary energies $E_\lambda=(\lambda+\delta)/2$ and $F_\lambda=(\lambda-\delta)/2$.
\par The equation at $\lambda$ alone does not force $Z_\lambda$ to vanish. What singles it out is that its scalar coordinate decays at both ends. The mixed terms decay because each contains one bound eigenfunction. In a continuum term insert the plane waves from \eqref{eq:scat-tail}. All terms with at least one remainder tend to zero by uniform tail convergence and the integrable majorant $C|q_{\alpha\beta}|/(s-\lambda)$. For a plane-wave term the phase divided by $x$ is one of $\pm(k+\ell),\pm(k-\ell)$. Both $k+\ell$ and $k-\ell=\delta/(k+\ell)$ are strictly monotone with nonvanishing derivative for $s>|\delta|$. Changing to that phase variable, with absolute Jacobian, preserves the $L^1$ norm of the amplitude. The Riemann--Lebesgue lemma gives the asserted decay.
\par This decay constrains the two factors differently if their energies are negative. Choose $\lambda<-|\delta|$ with $(\lambda-|\delta|)/2<\inf\sigma(H)$. Both auxiliary energies are negative. For $\delta>0$ write $E_\lambda=-\alpha^2$, $F_\lambda=-\beta^2$ with $0<\alpha<\beta$. At $+\infty$, the scalar coordinate is a combination of four products in the tail bases, with rates $e^{-(\alpha+\beta)x},e^{-(\beta-\alpha)x},e^{(\beta-\alpha)x},e^{(\alpha+\beta)x}$. Divide by the largest growing rate and take the limit to remove its coefficient, then do the same with the remaining growing rate. Both removed products have a growing factor at the \emph{lower} energy. This shows that the tensor lies in $S_{E_\lambda}\otimes L^d_{F_\lambda,+}$. At the other end the same reasoning places it in $S_{E_\lambda}\otimes L^d_{F_\lambda,-}$. The lines are distinct because their equality would make $F_\lambda$ an eigenvalue below the spectrum. In the basis consisting of one vector from each line, a tensor lying in both spaces has both coordinates zero. If $\delta<0$, interchange the two energy spaces. Thus $Z_\lambda=0$ for every sufficiently negative real $\lambda$.
\par We have made the integral state vanish, but we still need to recover its weights. For each $x$, let $\mu_x$ be the finite complex measure whose continuum density is $\sum_{\alpha,\beta}q_{\alpha\beta}A_{\alpha\beta}(x,\cdot)$ and whose atom at each $s_\rho$ has contribution $a_\rho A_\rho(x)$. The scalar coordinate of \eqref{eq:integrated-state} is its Cauchy transform. If $m$ is a lower bound strictly below all sums, this transform is holomorphic on the connected slit plane $\C\setminus[m,\infty)$, by dominated differentiation on compact subsets. Its vanishing for sufficiently negative real arguments makes it zero throughout that domain. For $a<b$ not atoms, the difference of the boundary values, integrated from $a$ to $b$ and divided by $2\pi i$, tends to $\mu_x((a,b))$: the kernel is the Poisson approximate identity, bounded after integration over $(a,b)$ and converging to the interval indicator off its endpoints. Thus $\mu_x=0$.
\par Choose a countable dense set of $x$ values to get one exceptional null set in $s$ for the continuum. For each $s$ outside it, continuity of the products extends the vanishing density to every $x$. Independence at unequal energies then gives all four zero coefficients. The mixed sums lie strictly below the continuum and are distinct for distinct $j$. At one such atom its two channel weights combine as a linear combination of continuum solutions times $\varphi_j$. On an interval where $\varphi_j$ is nonzero, the combination vanishes; uniqueness of the initial-value problem and the continuum basis force both coefficients to vanish.
\qedhere
\end{proof}
\subsection{From the observations to the initial state}\label{subsec:recover}
\begin{proof}[End of the proof of Theorem~\ref{thm:B}]
\par We can now apply fixed-gap injectivity to the observed density. Choose jointly measurable representatives of the evolutions. By \eqref{eq:density-cont} their densities agree in $L^1$ at every time. Write $\mathcal F u_0=(c_j;g_1,g_2)$, $\mathcal F v_0=(d_j;h_1,h_2)$, with arbitrary measurable continuum representatives, and set
\begin{equation}\label{eq:rank-kernel}
 Q_{\alpha\beta}(k,\ell)=g_\alpha(k)\overline{g_\beta(\ell)}-h_\alpha(k)\overline{h_\beta(\ell)}.
\end{equation}
\par The time variable distinguishes the gaps, but to test it we first need a justified expansion of the density. For smooth compactly supported continuum data the continuum--continuum contribution to the density difference has integrand $e^{-it(k^2-\ell^2)}Q_{\alpha\beta}(k,\ell)e_\alpha(x,k)\overline{e_\beta(x,\ell)}$. Test in space against $\phi\in C_c^\infty(\R)$ and in temporal frequency against $\chi\in C_c^\infty((-M,M))$. This expansion persists for arbitrary $L^2$ data. Indeed, approximate the four continuum coefficients by smooth compactly supported ones, leaving the bound coefficients unchanged. Unitarity gives convergence of the waves in $L^2$ uniformly in $t$ and \eqref{eq:density-cont} then gives uniform $L^1$ convergence of their densities. The time test is Schwartz. On the spectral side, \eqref{eq:shell} and the local bound on $e_\alpha$ control, for example, the tested continuum error by a constant depending on $\phi,\chi$ times
\[
 \sqrt{2M}\big(\|g_{\alpha,n}-g_\alpha\|_2\|g_{\beta,n}\|_2
                   +\|g_\alpha\|_2\|g_{\beta,n}-g_\beta\|_2\big).
\]
\par This tends to zero, as does the analogous term for $h$. In a mixed term the frequency cutoff forces $k$ to stay bounded, because the gap is $\pm(k^2+\kappa_j^2)$. There the $L^2$ approximation gives $L^1$ convergence by Cauchy--Schwarz. Hence the tested spectral expansion is justified in every block.

\par The tested expansion separates into a density in the gap variable and a finite set of point masses. Along a continuum gap $\delta$, the weight $q_{\alpha\beta,\delta}(s)$ is $Q_{\alpha\beta}(k,\ell)$ times the Jacobian factor in \eqref{eq:jac}. A positive mixed gap has $k=\sqrt{\delta-\kappa_j^2}$, $\delta>\kappa_j^2$; a negative one has $k=\sqrt{-\delta-\kappa_j^2}$, $\delta<-\kappa_j^2$. The respective weights are
\begin{equation}\label{eq:mixed-coef}
 \frac{g_\alpha(k)\overline{c_j}-h_\alpha(k)\overline{d_j}}{2k},\qquad
 \frac{c_j\overline{g_\alpha(k)}-d_j\overline{h_\alpha(k)}}{2k},
\end{equation}
\par respectively, since $|d\delta|=2k\,dk$. Denote by $G(\delta,x)$ the sum of the continuum and mixed expressions of the form on the right defining $W$ in \eqref{eq:fixed-relation}, with these coefficients. This is locally integrable in $\delta$ with values in $C(K)$ for each compact interval $K$. Indeed the local scattering bound and the strip estimate control the integral of the continuum supremum norm by $C_{I,K}\sum_{\alpha,\beta}(\|g_\alpha\|_2\|g_\beta\|_2+\|h_\alpha\|_2\|h_\beta\|_2)$ on $I$. For a mixed term, the $1/(2k)$ is canceled by the change of variables, leaving an integral of $L^2$ coefficients on a bounded $k$ interval. At almost every gap the continuum amplitudes are integrable, and dominated convergence gives continuity in $x$; measurability follows from the jointly measurable channels, evaluated on a countable dense subset of $K$.
\par For any fixed $\phi$, the tested temporal transform is now a locally finite measure. It has density $\int G(\delta,x)\phi(x)\dd x$ in $\delta$ and a finite atomic part from the bound--bound block. It is zero, so both parts separately vanish. Take for each $m$ a countable family of tests in $C_c^\infty((-m,m))$ dense in $L^1([-m,m])$. Outside the countable union of exceptional frequency sets and the exceptional sets for the continuum $L^1$ weights, $G$ pairs to zero with every test in these families. Continuity in $x$ gives $G(\delta,x)=0$ at every $x$ at each remaining gap. Apply fixed-gap injectivity to each such $\delta\ne0$. Tonelli and the inverse change \eqref{eq:jac}, locally Lipschitz in the open domain $s>|\delta|$, give $Q_{\alpha\beta}=0$ almost everywhere. The diagonal $k=\ell$ omitted in this argument is null. The vanishing of the mixed weights gives both mixed kernel blocks almost everywhere in $k>0$, since $k\mapsto\pm(k^2+\kappa_j^2)$ is a diffeomorphism there.

\par Only the bound--bound block remains. The temporal measure at those gaps is pure point, so a test supported near a single gap $\gamma$ isolates its coefficient. Continuity in $x$ makes the resulting identity pointwise:
\begin{equation}\label{eq:bound-block}
 \sum_{E_j-E_m=\gamma}(c_j\overline{c_m}-d_j\overline{d_m})\varphi_j(x)\varphi_m(x)=0.
\end{equation}
\par At a fixed gap the decay rates $e^{-(\kappa_j+\kappa_m)x}$ at $+\infty$ are distinct: given $S=\kappa_j+\kappa_m$ one has $\kappa_m-\kappa_j=\gamma/S$, which determines the ordered pair, including at gap zero. Divide by the slowest decaying exponential and let $x\to+\infty$; its leading tail constant is nonzero, so the selected coefficient vanishes. Repeat to eliminate each term.
\par All four spectral kernel blocks now agree. On $\HH=\C^N\oplus L^2(\R_+;\C^2)$ this says $U\otimes U=W\otimes W$, where $U=\mathcal F u_0$, $W=\mathcal F v_0$ and $(U\otimes U)Y=\langle Y,U\rangle U$. If $U=0$ then $W=0$; otherwise equality of ranges gives $W=\zeta U$ and equality of the operators gives $|\zeta|=1$. Applying the inverse unitary transform gives the stated conclusion for the original initial data.
\qedhere
\end{proof}
\section{Proof of Theorem \ref{thm:C}}\label{sec:C}
The potential vanishes on the observed half-line, so there we need only recover free waves and decaying bound modes. The density pairs a wave with its conjugate, but the current lets us replace this pairing by a Wronskian of \emph{two forward waves}. Their energies add rather than subtract. We will use this change to smooth both waves with one time filter, without assuming any extra regularity of the data.

\subsection{The free exterior model}\label{subsec:free}
For $F\in L^2(\R)$ let $\mathcal E_tF(y)=\int_{\R} F(k)e^{iky-itk^2}\dd k$ in the $L^2_y$ inverse-Fourier sense on $\R$, so $\|\mathcal E_tF\|_2=\sqrt{2\pi}\|F\|_2$.
\begin{lemma}[Free half-line model]\label{lem:half}
Let $N\ge0$, $0<\kappa_1<\cdots<\kappa_N$, $a_j,b_j\in\C$ and $F,G\in L^2(\R)$. For each $t$ let
\begin{equation}\label{eq:half-model}
 U(t,y)=\sum_{j=1}^N a_j e^{-\kappa_j y+it\kappa_j^2}+\mathcal E_tF(y),\qquad
 W(t,y)=\sum_{j=1}^N b_j e^{-\kappa_j y+it\kappa_j^2}+\mathcal E_tG(y)
\end{equation}
in $L^2(0,\infty)$. If $|U|=|W|$ almost everywhere on $\R\times(0,\infty)$, then $G=\zeta F$ almost everywhere and $b_j=\zeta a_j$ for every $j$, with one $\zeta\in\T$.
\end{lemma}
For smooth data the two steps are visible already. The density gives the current from the flux through a cutoff that is constant far out. Where $U\ne0$, the common modulus and current then give $W U_y-U W_y=0$. This identity uses no conjugates: a product of modes with time factors $e^{-itE}$ and $e^{-itF}$ oscillates at $E+F$. Multiplying that temporal frequency by $e^{-(E+F)}$ applies $e^{-E}$ and $e^{-F}$ separately. The gain is that the free profile at a fixed time becomes entire in $y$. The two issues for $L^2$ data are to justify the Wronskian without dividing by the wave and to preserve its identity when filtering.

\begin{proof}
\par We first justify the current by passing from smooth data to the given $L^2$ data. Approximate $F,G$ by $C_c^\infty(\R)$ functions, keeping the bound coefficients fixed. By Plancherel and dominated convergence the waves are continuous in time into $L^2(0,\infty)$, and the approximants converge in that norm uniformly in time. Their densities therefore converge uniformly in $L^1_y$ by \eqref{eq:density-cont}. To pass to the current we need half a derivative on each factor: this follows from convergence in $L^2(J;H^{1/2}(K))$ for compact time intervals $J$ and compact spatial intervals $K\Subset(0,\infty)$. Here $H^{1/2}(K)$ is measured by its $L^2(K)$ norm and the Gagliardo seminorm with kernel $|x-y|^{-2}$ \cite[Section 2]{dnpv}. Its smoothing estimate follows directly from the free dispersion relation.
\par In the free part restrict first to $|k|\ge1$, writing $F_{\rm hi}=\mathbf1_{\{|k|\ge1\}}F$. On each sign of $k$, Plancherel in $t$ with the change $k\mapsto k^2$ gives a squared trace norm bounded by a constant times $\int |F_{\rm hi}|^2/|k|$. For the spatial difference at $x+h$ and $x$, replace the amplitude by $(e^{ikh}-1)F_{\rm hi}$. Thus, uniformly in $x$,
\begin{equation}\label{eq:smoothing-diff}
 \|\mathcal E_t F_{\rm hi}(x+h)-\mathcal E_t F_{\rm hi}(x)\|_{L^2_t(\R)}^2
 \ \lesssim\ \int_{|k|\ge1}|F(k)|^2\frac{|e^{ikh}-1|^2}{|k|}\dd k.
\end{equation}
\par Integrate over $x\in K$ and $h$ with weight $|h|^{-2}$; the integral of $|e^{ikh}-1|^2/|h|^2$ equals a finite constant times $|k|$. This proves the seminorm estimate first for smooth frequency data and then for $L^2$ by completion. The low frequency part has uniform $H^1(K)$ bounds by Cauchy--Schwarz on $|k|<1$, and the finite bound sum does as well. This proves the required convergence, with a norm bound uniform when $J$ is translated at fixed length. Multiplication by a smooth cutoff interior to $K$ gives the same control in $H^{1/2}(\R)$ by the Gagliardo formula. We will also use the fact that the profiles are bounded in space for almost every time. The free Strichartz bound $\|\mathcal E_t F\|_{L_t^4 L_y^\infty}\lesssim\|F\|_2$ \cite{keeltao} gives this for the continuum; the bound sum is bounded on $y>0$.

\par With that regularity, one factor can carry the derivative and the other can serve as its test. For a wave $w$ in the model, define the complex current at almost every time by $\langle \overline w\,w_y,\phi\rangle=\langle w_y,\overline w\phi\rangle$, using bilinear $H^{-1/2}$--$H^{1/2}$ duality and local cutoffs for $\phi\in C_c^\infty(0,\infty)$. Write $\jj_w=\operatorname{Im}(\overline w\,w_y)$.\par To read this current from the density, we integrate from the free end. For real $\phi$, test the continuity equation of each smooth approximant against the bounded primitive $a(y)=\int_0^y\phi(r)\dd r$. There is no left boundary term, since $a=0$ near zero, and no right boundary term by decay of the smooth-frequency solutions and the exponentials. This gives
\begin{equation}\label{eq:half-current}
 \frac{d}{dt}\int_0^\infty a(y)|w(t,y)|^2\dd y = 2\langle \jj_w(t),\phi\rangle .
\end{equation}
\par Both sides pass to the limit. On the left use $L^1$ convergence of the densities. On the right, the error for each time is bounded by the local $H^{1/2}$ norm of the wave difference times the sum of the local $H^{1/2}$ norms of the waves. Cauchy--Schwarz in time makes this error tend to zero in $L^1_{\rm loc}$. Thus \eqref{eq:half-current} determines the imaginary part of the current from the density for the original waves. The same approximation gives its real part through $2\operatorname{Re}(\overline w w_y)=\partial_y|w|^2$. For a countable dense family of tests on a compact exhaustion of the half-line, remove the corresponding exceptional times. Continuity of the pairings then gives equality as spatial distributions for almost every time.

\par The complex currents agree, but we still need to remove the conjugates. Fix a time at which this identity holds, take a spatial test $\phi$, and put $p=U(t),q=W(t)$ after multiplying by a common real cutoff equal to one near $\supp\phi$. They now belong to $H^{1/2}(\R)\cap L^\infty$. The common cutoff preserves $|p|=|q|$ and equality of complex currents, since the extra cutoff-derivative term is proportional to the common density. Put $\rho=|p|^2=|q|^2$. Multiplying by $pq$ brings a factor of $\rho$ to both sides. Rather than cancel it at a zero of the wave, we test against $\phi pq/(\rho+\varepsilon)$ for $\varepsilon>0$.\par We can use this test by approximation: the quotient times $\phi$ is bounded, compactly supported and in $H^{1/2}$ by the difference-quotient product and Lipschitz composition bounds. Mollify it with bounded smooth functions supported in the half-line, converging almost everywhere and in $H^{1/2}$. Their products with $\bar p$ and $\bar q$ converge in $H^{1/2}$: in the difference seminorm, use the uniform bound for the fixed factor in the term with the test difference; for the term containing $p(x)-p(y)$ or $q(x)-q(y)$ use dominated convergence and the uniform bounds on the tests.
\par With that test the conjugates disappear: $\overline p\,p_y=\overline q\,q_y$ gives $\langle p_y,\phi\rho q/(\rho+\varepsilon)\rangle=\langle q_y,\phi\rho p/(\rho+\varepsilon)\rangle$. The omitted part on either side involves $T_\varepsilon(z)=\varepsilon z/(|z|^2+\varepsilon)$. These maps vanish at zero, are uniformly Lipschitz (rescale $z$ by $\sqrt{\varepsilon}$), and tend to zero pointwise. Dominated convergence in $L^2$ and in the Gagliardo seminorm gives $T_\varepsilon(p),T_\varepsilon(q)\to0$ in $H^{1/2}$. Taking the limit yields
\begin{equation}\label{eq:weak-wronskian}
 W U_y-U W_y=0\qquad\text{in }\dist(0,\infty)\text{ for almost every }t.
\end{equation}

\par Now the vanishing product contains two forward waves. If their energies are $E$ and $E'$, a filter that multiplies their sum by $e^{-(E+E')}$ damps each factor separately. Because the spectrum is bounded below, we can realize this filter by an ordinary Schwartz time test. Indeed, put $E_*=-\kappa_N^2$ if $N>0$ and $E_*=0$ otherwise. Choose a smooth cutoff $\theta$ equal to one on $[2E_*,\infty)$ and zero on $(-\infty,2E_*-1]$. Our time test is
\[
 K_0(t)=\frac1{2\pi}\int_\R e^{it\omega}\theta(\omega)e^{-\omega}\dd\omega.
\]
\par Its multiplier is Schwartz and equals $e^{-\omega}$ at every energy sum $\omega$. Testing the Wronskian of the smooth approximants with $K_0$ therefore gives the Wronskian of the separately damped profiles. For the original data those profiles are
\begin{equation}\label{eq:entire-profiles}
 P_U(z)=\sum_j a_j e^{\kappa_j^2-\kappa_j z}+\int_\R e^{-k^2}F(k)e^{ikz}\dd k,
 \qquad
 P_W(z)=\sum_j b_j e^{\kappa_j^2-\kappa_j z}+\int_\R e^{-k^2}G(k)e^{ikz}\dd k.
\end{equation}
\par The multiplier $\theta$ is also one at every individual energy, since $E_*\le0$, so integrating each wave against $K_0(t)$ gives its own profile on $y>0$. This statement passes to $L^2(0,\infty)$ by the uniform $L^2$ approximation.\par For the bilinear identity we must also pass to the limit in the Wronskians. Against any compactly supported spatial test, the convergence of the weak bilinear products in $L^1_t$ is uniform on translated unit time intervals by the local smoothing estimate and duality, as for the complex currents. Summing with the rapidly decaying suprema of $|K_0|$ on those intervals gives convergence for this time test. On the filtered side, the profiles and all their derivatives converge locally uniformly in $z\in\C$, because $|k|^m e^{-k^2+L|k|}\in L^2_k$ for every $m\ge0$ and every finite $L$. These same bounds show the profiles are entire. By \eqref{eq:weak-wronskian}, their Wronskian vanishes on $y>0$, and hence on $\C$.

\par Analyticity now turns the local phase relation into one global scalar. If $P_U$ is not identically zero, the quotient $P_W/P_U$ has derivative zero on a disk where $P_U\ne0$. The identity theorem gives $P_W=\zeta P_U$ on $\C$.\par Does a relation between damped profiles determine the original coefficients? In a zero profile the Fourier integral stays bounded on the real axis, since $e^{-k^2}F\in L^1$. If $N>0$, divide by $e^{-\kappa_N y}$ and let $y\to-\infty$ to get $a_N=0$. Repeat in decreasing order until no bound coefficient remains. Fourier uniqueness then gives $e^{-k^2}F=0$, hence $F=0$. This proves injectivity of \eqref{eq:entire-profiles}, so $G=\zeta F$ and $b_j=\zeta a_j$ without taking a limit in the damping parameter.\par Since $P_U$ is a time average of the observed wave, that wave cannot be zero almost everywhere. Now $|W|=|U|$ gives $|\zeta|=1$. If instead $P_U=0$, injectivity gives $U=0$ and equality of moduli gives $W=0$ on the observed half-line. Its time average there is therefore zero; by the identity theorem $P_W=0$ and injectivity gives zero coefficients for $W$, so take $\zeta=1$.
\qedhere
\end{proof}

\subsection{Return to the spectral data}\label{subsec:exterior}
\begin{proof}[End of the proof of Theorem~\ref{thm:C}]
\par Translate $R$ to zero and use the scattering representation. On $y>0$, the bound eigenfunction $\varphi_j$ is $\alpha_j e^{-\kappa_j y}$ by square integrability; $\alpha_j\ne0$ by uniqueness for the ordinary differential equation. In the normalization of Proposition~\ref{prop:scat}, the channels are $(2\pi)^{-1/2}T(k)e^{iky}$ and $(2\pi)^{-1/2}(e^{-iky}+R_+(k)e^{iky})$. These formulas follow from the Jost solutions and the scattering identity at the free end. Nonzero transmission for $k>0$ also follows directly: a zero of $T$ would make the first physical solution and its derivative zero on the free side, contrary to its nonzero incident wave on the left.
\par For $\mathcal F u_0=(c_j;g_1,g_2)$ define $F_u(k)=(2\pi)^{-1/2}(T(k)g_1(k)+R_+(k)g_2(k))$ for $k>0$ and $F_u(k)=(2\pi)^{-1/2}g_2(-k)$ for $k<0$. This is in $L^2(\R)$ by boundedness of the scattering coefficients. With $a_j=c_j\alpha_j$ it gives exactly \eqref{eq:half-model} on the exterior, by the substitution $k\mapsto-k$ in the incoming wave. The formulas for $v_0$ are the same with $d_j,h_1,h_2$. These identities hold in $L^2$ by approximate spectral truncation and Plancherel. The half-line model gives $d_j\alpha_j=\zeta c_j\alpha_j$ and $F_v=\zeta F_u$. Thus $d_j=\zeta c_j$. Negative momenta give $h_2=\zeta g_2$; positive momenta now give $T(k)(h_1(k)-\zeta g_1(k))=0$ almost everywhere, so $h_1=\zeta g_1$. Unitarity gives $v_0=\zeta u_0$.
\qedhere
\end{proof}

\medskip
The two low-regularity proofs use opposite temporal combinations. In Theorem~\ref{thm:B} the observed density first isolates energy differences; both spatial infinities are then used to separate the sums. In Theorem~\ref{thm:C} the density determines a different product, the bilinear Wronskian. Its energy sums can be damped on the free side before any attempt to recover phase. The entire functions in that argument belong to the free spectral representation, not to the solution across the potential. This is why data on one side are enough there, without requiring analytic spatial regularity of the original $L^2$ wave.

\end{document}